\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,mathrsfs}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tot}{\operatorname{Tot}}
\title{Ordinary divisor restriction realizes Verschiebung and prescribed Jacobian cokernels}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning efforts max and ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Ordinary divisor restriction realizes Verschiebung and prescribed Jacobian cokernels},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning efforts max and ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let \(C\) be any smooth projective curve of genus at least two
over an algebraically closed field \(k\). In each local dimension
at least three we construct a regular punctured pair whose whole
restriction on algebraically trivial divisor classes is
Verschiebung on the geometric points of \(J(C)\) in positive
characteristic. In characteristic zero its source is zero and
its target is \(J(C)(k)\), also over countable fields. In
dimension at least four the same pairs have surjective restriction
on full Picard groups, with kernel an additive vector space of
any prescribed dimension from two to the smaller of the genus
and the local dimension minus one. In dimension three the full
map is again onto, with kernel \((k,+)^2\oplus\Z\).
In every dimension the additive part is the image of the section
equation on \(H^2_{\mathfrak m}(R)\), a module of length \(g+N-1\).
A first-order extension of \(J(C)\) by a vector group accounts
for the difference between the two restrictions.
For general excellent henselian punctures, the ordinary divisors are
identified with the points of the largest abelian subvariety of the
local Picard scheme. A single actual line bundle realizes that
subvariety up to isogeny. The restriction is the ordinary divisor
relation in Grothendieck's local cycle question.
\end{abstract}

\section{Divisor restriction}
For an excellent henselian normal local \(k\)-domain \(R\) of
dimension \(N\), fix a coefficient field \(k\) mapping
isomorphically to its algebraically closed residue field. Write
\(X=\Spec R-\{\mathfrak m\}\) and \(Y=V(f)\cap X\) for
\(0\ne f\in\mathfrak m\). Assume \(X\) and \(Y\) are regular.
Write \(J^1(U)\subset\Pic(U)\) for differences of line bundles
at two points of a smooth connected projective parameter curve,
and finite sums of such differences. The product \(U\times_k P\)
is fixed when taking both fibres. This is the ordinary divisor
relation in Grothendieck's local cycle question
\cite[cote 14, folios 105--108]{GrothArchive}.

\begin{theorem}\label{examples}
Fix \(N\ge3\), a smooth connected projective curve \(C/k\) of
genus \(g\ge2\), and \(2\le q\le\min(g,N-1)\). There is a pair
as above with \(R\) the strict henselization of an algebraic local
domain, for which the entire map \(J^1(X)\to J^1(Y)\) is
isomorphic to
\[
 \begin{cases}
 0\longrightarrow J(C)(k),&\operatorname{char} k=0,\\
 J(C)^{(p)}(k)\xrightarrow{\operatorname{Ver}}J(C)(k),
          &\operatorname{char} k=p>0 .
 \end{cases}
\]
If \(N\ge4\), the same pair fits into an exact sequence
\[
   0\longrightarrow (k,+)^q\longrightarrow\Pic(X)
      \longrightarrow\Pic(Y)\longrightarrow0 .
\]
For \(N=3\) the full Picard map is also onto, with kernel
abstractly \((k,+)^2\oplus\Z\). In positive characteristic the
ordinary kernel lies in the additive subgroup and its dimension
over \(\mathbb F_p\) equals the \(p\)-rank of \(C\).
Already for \(q=2\), at fixed \(N\) and \(k\), this dimension is
unbounded as \(C\) varies.
In characteristic zero the rational ordinary cokernel has dimension
\(|k|\) for each prescribed curve.

Put \(H_R=H^2_{\mathfrak m}(R)\),
\(U=H^0(\PP^{N-2},\OO(1))\), \(T=H^0(C,K_C)\).
Here \(K_C\) is the canonical line. Then
\[
  \mathfrak m H_R=\operatorname{Soc}(H_R)=U,\qquad
  H_R/\mathfrak m H_R=T^\vee,\qquad \mathfrak m^2H_R=0 .
\]
The action of the first exceptional jets \(U\otimes T\) is
contraction on \(T^\vee\). The image \(fH_R\) is the additive
part of the full Picard kernel. In particular
\[
 \dim_k H_R=g+N-1,\qquad
 \dim_k H^1_{\mathfrak m}(R/f)=g+N-1-q .
\]
The depths of \(R\) and \(R/f\) are respectively two and one.
\end{theorem}
Bhatt and de Jong prove a \(p\)-primary bound for full local Picard
restriction. Their split \(\PP^n\times C\) cone, polarized by
\(\OO(1)\boxtimes K_C\), has the same additive first jet.
Their decomposable hyperplane has a reducible section
\cite[Th.~0.1 and Exs.~1.31, 1.35]{BdJ}; Koll\'ar describes the unipotent kernel for normal
algebraic germs of dimension at least four \cite[Th.~1.7(ii)]{Kollar}.
Danilov computes the difference between graded and completed divisor
class groups of a cone by the unit filtration on its blown-up vertex
\cite[\S\S3--4, pp.~496--498]{Danilov}.
The theorem identifies the ordinary map inside a surjection on
full Picard groups. The curve and its Jacobian are prescribed
before the punctured pair is chosen.

\begin{theorem}\label{general}
For \(N\ge3\), let \(G_X\) be Boutot's local Picard scheme.
It contains a unique largest abelian subvariety \(A_X\), and
\(J^1(X)=A_X(k)\). There are a positive integer \(n\) and a
line bundle on \(X\times_k A_X\), trivial over \(0\), whose
point map is \([n]:A_X\to A_X\subset G_X\).
For \(N\ge3\) restriction on ordinary divisors is injective in
characteristic zero and has finite \(p\)-primary kernel in
characteristic \(p>0\). For \(N\ge4\), write \(A_Y\) for the
product of the corresponding abelian varieties of the normal local
branches of \(R/f\). In characteristic zero restriction
identifies \(A_X\) with an abelian subvariety of \(A_Y\).
In characteristic \(p>0\) the morphism \(A_X\to A_Y\) is an
isogeny of \(p\)-power degree. These comparisons commute with
composition of regular punctured principal sections in this range.
\end{theorem}
Here the zero abelian variety is allowed; its identity counts as an
isogeny of degree one.
We first construct the pairs in Theorem~\ref{examples}. On these
pairs a first-order extension of \(J(C)\) by a vector group, computed
by Illusie's formula \cite[Th.~2.6, (2.7.2), pp.~166--167]{BL_Illusie1972Local},
accounts for the difference between the two restrictions. We then
compare the Picard functor on henselized parameter products
with line bundles on the fixed product, using Elkik's comparison
and de Jong's alteration. This gives Theorem~\ref{general}
and the dimension ranges at the end.

\section{Choosing the curve and its first jet}
Put \(J=J(C)\) and \(K_C=\omega_C\). Serre duality represents
a functional on \(H^0(C,K_C^2)\) by a tangent vector
\(\xi\in H^1(C,T_C)\). Write
\(Q_\xi(w,z)=\langle\xi,wz\rangle\).

\begin{lemma}\label{choose}
There is a tangent class for which \(Q_\xi\) is nondegenerate,
and it is the Kodaira--Spencer class of a smooth projective
algebraic family of curves over a smooth pointed curve.
In characteristic zero one can choose a class
\(\alpha\in H^1(J,\OO_J)\) with nonzero pullback to every
nonzero abelian subvariety of \(J\).
\end{lemma}
Favale and Pirola prove the full-rank variation over the complex
numbers \cite[Lem.~1.3]{FavalePirola}. Evaluation of forms gives
the following argument in arbitrary characteristic.
\begin{proof}
Choose \(g\) distinct points of \(C\) whose evaluation
functionals on \(H^0(K_C)\) are independent. If the functionals
already chosen have a common nonzero vector, any point away from
the zeros of that differential enlarges their span. Trivialize
\(K_C\) at these points. The sum of the corresponding evaluations
on \(K_C^2\) gives the identity Gram matrix in the dual basis.
The argument works in characteristic two.

Embed \(C\) by a nonspecial very ample complete linear system.
The Euler sequence gives \(H^1(T_{\PP^b}|_C)=0\), so the normal
sequence gives \(H^1(N_{C/\PP^b})=0\) and a surjection from the
normal sections onto \(H^1(T_C)\). Grothendieck's Hilbert-scheme
criterion gives a smooth Hilbert point with these normal sections
as tangent space \cite[exp.~221, Cor.~5.4, p.~271]{FGAHilb}, \cite[Th.~1.1(b),(c)]{HartDeform}. The boundary is the tangent
cocycle obtained by subtracting local lifts of a normal motion.
Pull the universal family back along the inverse image of a
tangent line in an \'{e}tale chart there, and shrink the resulting
pointed smooth curve to the smooth locus of the family.

For the last assertion work over a finitely generated field
\(K\subset k\) of characteristic zero defining \(J\), a basis of
\(H^1(J,\OO_J)\), and a finite set of integral generators of
\(\operatorname{End}_k(J)\). Such generators exist by
\cite[Th.~12.5]{MilneAV}. Every abelian subvariety \(B\) of
\(J\) is the image of an endomorphism: choose a complementary
subvariety by Poincar\'e reducibility and clear the denominator
of the projection \cite[Prop.~12.1]{MilneAV}. Consequently
every \(B\) is defined over this one field \(K\). For \(B\ne0\)
the pullback \(H^1(J,\OO_J)\to H^1(B,\OO_B)\) is surjective,
by the same isogeny decomposition in characteristic zero.
Its kernel is a proper \(K\)-linear subspace after base change.
Choose \(g\) scalars linearly independent over \(K\) as
coordinates of \(\alpha\). They exist even when \(k\) is
countable: \(K\) is finite over a purely transcendental
extension of \(\Q\), whereas roots of unity have arbitrarily
large degrees over that extension. This vector lies in no
proper subspace defined over \(K\).
\end{proof}

Set \(m=N-2\). We choose \(q\) independent sections
\(z_0,\ldots,z_{q-1}\in H^0(C,K_C)\). Their span will be
base-point-free and their first section will satisfy one more
condition. Via \(Q_\xi\), Serre duality and the Abel isomorphism
\(H^1(J,\OO_J)=H^1(C,\OO_C)\), a section \(z\) specifies a
linear functional \(Q_\xi(-,z)\) and a class
\(\alpha_z\in H^1(J,\OO_J)\).
In characteristic zero take \(z_0\) giving the last class of
Lemma~\ref{choose}. In characteristic \(p\) put \(v=\operatorname{Ver}\)
and \(D=\ker(v:J^{(p)}\to J)\). There is an isomorphism
\[
 \operatorname{Hom}(D,\mathbb G_a)
       \simeq\operatorname{Ext}^1(J,\mathbb G_a)
       = H^1(J,\OO_J).
\]
Indeed abelian varieties have no additive characters, and pullback
by \(v\) on this Ext group is the differential of its dual
relative Frobenius, hence zero
by Serre's vector-extension formula \cite[Ch.~VII, Ths.~7 and 9]{SerreGroups}; see Oort \cite[III.17]{Oort}, Brion
\cite[\S3.2.3, (3.8)]{Brion} and the dual-isogeny calculation
\cite[\S2.3]{BL_HaconPatakLocal}.
For each nonzero geometric point of \(D\) some additive character
is nonzero there: take a linear functional on the constant
elementary abelian quotient \(D/D^\circ\). Thus finitely many
proper linear hyperplanes are excluded in choosing
\(\alpha_{z_0}\) nonzero on every such point. Choose \(z_0\ne0\)
also if \(D(k)=0\). In either characteristic \(K_C\) is
base-point-free, so \(z_1\) can be taken nonzero at every zero
of \(z_0\); these zeros form a nonempty finite set. Extend
\(z_0,z_1\) to \(q\) independent sections.

Let \(V=\PP^m\times C\), \(L=\OO(1)\boxtimes K_C\), with
homogeneous coordinates \(x_0,\ldots,x_m\). The section
\(\ell=\sum_{i<q} x_i z_i\) cuts out a smooth divisor \(H\).
It is the projective bundle of lines in the kernel of the
surjection \(\OO_C^{m+1}\to K_C\). When \(m=1\) it is \(C\).
Lift the \(z_i\) to relative canonical sections on the family of
Lemma~\ref{choose}, after shrinking its affine base \(S\) about
the marked point; relative duality and base change give a locally
free Hodge bundle. With the resulting section \(\widetilde\ell\),
a parameter \(u\) on \(S\) and the fibre variable \(\tau\) of the
negative line bundle, take
\[
 u=\tau\,\widetilde\ell
 \quad\text{in}\quad
 \Tot\bigl((\OO(1)\boxtimes\omega_{\mathscr C/S})^{-1}\bigr).
\]
The graph is smooth along \(V\), since \(du\) and the fibre
coordinate differential are independent there. The full relative
section cone contracts its zero section properly. A high
Veronese power is normally generated after shrinking the base;
the power map on the line bundles is finite and its Veronese
contraction is projective. Off the zero section the full graded
ring recovers all integer degrees on each homogeneous chart by
clearing powers of its denominator, so contraction there is an
isomorphism. The equation descends to the cone. The fibre over
the marked vertex is \(V\). Remove the proper image of the
nonsmooth locus and retain the component containing the connected
\(V\). Its regular model factors through the normalization
of its image; the fibre is connected, so there is a unique
normalized vertex. On taking the strict henselization \(R\)
there, we obtain a regular projective model \(Z\), regular
puncture \(X\), and \(\mathfrak m_R\OO_Z=I_V\): lifted
degree-one sections generate \(I_V\) along \(V\), and every
element of the normalized maximal ideal vanishes on \(V\).
Here \(I_V/I_V^2=L\). Cutting by \(f=u\) off the exceptional
divisor gives a regular target \(Y\) with proper transform
\(Z'\) the base change of the negative line bundle over \(H\).
It has its radial projection to \(H\); the fibre ideal on the
proper transform is generated by its zero section.

\section{Computing both Picard maps on the same pair}
Write \(E=2V\), \(E'=2H\), and \(U=H^1(V,L)=H^0(\PP^m,\OO(1))\),
using the trace on \(C\). The restriction \(U\to H^1(H,L|_H)\)
is surjective with kernel \(U_q=\langle x_0,\ldots,x_{q-1}\rangle\).
Indeed the hyperplane sequence identifies this kernel with the
image of multiplication by \(\ell\) on \(H^1(V,\OO_V)\), and
duality on \(C\) gives this span. The equality \(H^2(V,\OO_V)=0\)
gives surjectivity. K\"unneth and curve duality give
\(H^2(V,L^n)=0\) for \(n\ge1\) and \(H^1(V,L^n)=0\) for \(n\ge2\).
The hyperplane sequence gives \(H^1(H,L_H^n)=H^2(H,L_H^n)=0\)
for \(n\ge2\), where \(L_H=L|_H\).

Restriction is an isomorphism \(\Pic(Z)\to\Pic(E)\), and likewise
\(\Pic(Z')\to\Pic(E')\). In fact the sequence of units for one
thickening has additive kernel \(L^n\) (respectively \(L_H^n\)).
The preceding vanishing gives all lifts from the second
neighbourhood and uniqueness of their isomorphism class at
each order. We recall how passage to the henselian ring works.
Proper Grothendieck existence algebraizes the compatible
formal line bundle over the completion. Its finite gluing data
descend to a smooth algebra over the excellent ring by
Popescu's theorem. After enlarging this stage, the prescribed
finite-jet isomorphism also descends modulo a power of
\(\mathfrak m_R\) cutting out that jet. Lift the reduction of
the smooth parameter map to \(R\) by henselian lifting
\cite[Tags 088E, 07GC, 09RF, 0H74]{Stacks}.
For injectivity, a bundle trivial at the second neighbourhood
is trivial on all thickenings. The vanishing of \(H^1(L^n)\)
for \(n\ge2\) lets its trivializations be chosen compatibly.
A nowhere-vanishing section on the completion then gives a
section on the closed fibre in the base change of \(H^0\) by
properness and flat completion. Lift that residue section
to \(H^0(Z,\mathcal M)\). Its closed zero locus misses the
closed fibre, hence is empty by properness. The same proof
applies on the target. For a bundle family on a proper model
times a projective parameter curve, the smooth approximation
argument preserves the full prescribed finite jet of the family.

Restriction \(\Pic(E)\to\Pic(V)\) is onto, with additive kernel
\(U\), by the units sequence and \(H^2(V,L)=0\). Constants
lift, so the vector kernel injects. On \(E'\) the extension
splits by radial pullback, with vector part \(U/U_q\). The
map of the two vector parts is the quotient just computed.
For \(m\ge2\), the map \(\Pic(V)\to\Pic(H)\) is an isomorphism:
besides \(\Pic(C)\) both groups are generated relatively by the
same tautological hyperplane class. Thus the map on second
neighbourhoods is surjective, with kernel \(U_q\).
For \(m=1\) one has \(q=2\). The hyperplane is the graph over
\(C\) of the basepoint-free canonical pencil, with the two
coordinates interchanged up to sign. Thus \(h=\OO_{\PP^1}(1)\)
restricts to \(K_C\) and \(L_H=K_C^2\). This has
\(H^1(C,K_C^2)=0\), so the target has no additive part.
The map \(\Pic(V)=\Pic(C)\oplus\Z h\to\Pic(H)=\Pic(C)\)
sends \((M,a)\) to \(M\otimes K_C^a\). It is split surjective,
with kernel generated by \((K_C^{-1},1)\). The kernel on
the second neighbourhoods is therefore an extension of \(\Z\)
by \(U_2=(k,+)^2\). Any lift of a generator splits it as an
abstract abelian group. On the constructed graph one such lift
is the restriction of \(\OO_{\PP^1}(1)\) tensored with the inverse
of the relative canonical line of the curve family.
It is trivial on \(H\), and \(\Pic(E')=\Pic(H)\), so it belongs
to the kernel on the full punctures.
The two exceptional divisors have matching normal bundles:
the pullback of \(V\) on the proper transform is \(H\).
Localization on the two regular models quotients their Picard
groups by these matching cyclic subgroups. The target exceptional
class has infinite order since \(L_H\) is ample on the
positive-dimensional \(H\). Thus localization preserves the
computed kernel in both cases. In dimension three all finite-order
ordinary kernel points have zero image in the integer quotient,
and hence belong to \(U_2\).

In characteristic zero the point group of any nonzero Jacobian
has rational rank \(|k|\) by Frey and Jarden
\cite[Th.~10.1, p.~126]{FreyJarden}. Once the ordinary map
below is identified, this computes the full rational cokernel
for \emph{every} prescribed \(C\).
We compute the local cohomology that detects the additive subgroup.
Write \(I=\OO_Z(-V)\). For \(a>0\), K\"unneth gives
\(H^0(V,L^{-a})=H^1(V,L^{-a})=0\): both
\(\OO_{\PP^m}(-a)\) and \(K_C^{-a}\) have zero \(H^0\).
The Cartier sequence for successive twists by \(V\) therefore
identifies all \(H^1(Z,\OO_Z(aV))\) for \(a\ge0\). Their colimit
is \(H^1(X,\OO_X)=H_R\), since the open complement of a Cartier
divisor is an affine open immersion and its pushforward is the
union of these twists. Formal functions \cite[Tag 02OC]{Stacks}
identifies the completion of the finite module \(H^1(Z,\OO_Z)\)
with the limit of \(H^1(\OO_{nV})\). The \(H^1,H^2\) of
\(L^n\) vanish for \(n\ge2\), so this limit is \(H^1(E,\OO_E)\),
where \(E=2V\). It is killed by \(\mathfrak m^2\).
Consequently the finite module equals its completion and has
this same description over \(R\).

In the sequence of the first thickening, constants lift and
\(H^2(V,L)=0\), yielding
\[
 0\longrightarrow H^1(V,L)=U\longrightarrow H_R
 \longrightarrow H^1(V,\OO_V)=T^\vee\longrightarrow0.
\]
We use the trace on \(H^1(C,K_C)\) in the first identification.
The map \(\mathfrak m\to H^0(V,L)=U\otimes T\) of first
jets is onto. Indeed \(H^1(Z,I^2)=0\) by formal functions:
all the layers of \(I^2/\mathfrak m^n I^2\) are positive twists
\(L^j\) with \(j\ge2\). Also \(H^0(Z,\OO_Z)=R\) by normality
and proper birationality, so \(H^0(Z,I)=\mathfrak m\).
Multiplication from \(H_R/U\) to \(U\) is the cup product by
the first jet; on a \v Cech cocycle it multiplies the reduction
of the cocycle by that jet. K\"unneth and curve duality identify
this operation with the contraction
\((U\otimes T)\otimes T^\vee\to U\).
Every nonzero element of \(T^\vee\) has nonzero contraction by
some jet, and these contractions span \(U\). Thus the submodule
\(U\) is both the image of \(\mathfrak m\) and the socle.
The first jet of \(f\) is \(\ell=\sum_{i<q}x_i z_i\), of rank
\(q\). Its image is exactly the same \(U_q\subset H^1(V,L)\)
as in the units calculation, where \(x\) corresponds to \(1+x\).
The long exact sequence of \(0\to R\xrightarrow{f}R\to R/f\to0\)
gives \(H^1_{\mathfrak m}(R/f)=\ker(f:H_R\to H_R)\).
This proves the dimensions and depths in Theorem~\ref{examples}.

For ordinary classes the base-pointed part of \(\Pic(E)\)
lying over \(J=\Pic^0(V)\) is an extension of algebraic groups
\[
           0\longrightarrow U\longrightarrow G
             \xrightarrow{\pi}J\longrightarrow0.
\]
To see this directly, lift the normalized Poincar\'e bundle
over affine opens of \(J\). The obstruction lies in \(H^2(V,L)=0\),
the lifts form torsors under \(U\) after dividing by base
bundles, and tensor product gives their group law.
The \(x_i\)-coordinate of the extension in
\(\operatorname{Ext}^1(J,U)\) is \(\alpha_{z_i}\) for \(i<q\)
and is zero otherwise, up to common sign. Indeed \(u=\tau
\widetilde\ell\) gives the first-jet class \(\ell\xi\).
Illusie's obstruction is its contraction with the relative
Atiyah class of the Poincar\'e bundle \cite[Th.~2.6,
(2.7.2), pp.~166--167]{BL_Illusie1972Local}. The mixed component
is the identity tensor: under the Abel map it becomes the
diagonal class on \(C\times C\); the normalization factors
have zero mixed component \cite[\S1 and Lem.~9.5]{MilneJ}.
Equivalently, on overlaps the derivation defining the thickening
acts on a transition unit and is divided by that same unit.
The resulting Serre pairing is exactly \(Q_\xi(-,z_i)\).

Every ordinary source difference comes from a morphism to \(G\)
on the parameter curve: close its line bundle as a divisor on
the regular product \(Z\times P\), and divide by its fibre
over the base point of \(P\). The restriction to \(V\) now
has class in \(J\). There is no ambiguity in the value of the
difference on \(E\). Twisting the extension by an exceptional
component of \(Z\times P\) adds the same multiple of \(V\)
at both endpoints. Conversely the point group of \(G\) coming
from such families maps injectively to \(\Pic(X)\): a class of
\(\OO_Z(aV)\) restricting to an algebraically trivial line
bundle on \(V\) has \(a=0\) by ampleness of \(L\). The same
arguments on \(Z'\) identify \(J^1(Y)\) with \(J(k)\) for
all \(m\ge1\). Its vector coordinate in the split \(E'\) is
constant on each projective parameter, and every Jacobian
point is realized by radial pullback of the diagonal family
on \(C\).

In characteristic zero the composite of a pointed parameter
curve \(P\to G\) with \(\pi\) is induced by a homomorphism
\(a:J(P)\to J\). Its pulled-back extension on \(P\) has a
section, so each \(a^*\alpha_{z_i}\) vanishes: Abel pullback
identifies \(H^1(J(P),\OO)\) with \(H^1(P,\OO)\).
If the image \(B\) of \(a\) were nonzero,
\(\alpha_{z_0}|_B\ne0\) by construction. Pullback by the
surjection \(J(P)\to B\) is injective on \(H^1(\OO)\):
a complement to the connected kernel gives an isogeny, which
has invertible differential on the dual in characteristic zero.
This contradiction gives \(a=0\). The entire pointed curve
therefore maps into \(U\), where properness makes it constant.
This proves the asserted zero source even over \(\overline{\Q}\).

In characteristic \(p\), the pullback of \(G\) by \(v\) splits
uniquely. Write \(b:J^{(p)}\to G\) for its section over \(v\).
On \(D=\ker v\) its \(x_0\)-coordinate is the character
corresponding to \(\alpha_{z_0}\) by the connecting isomorphism.
It is nonzero on every nonzero point of \(D(k)\). It follows
that \(b\) is injective on all geometric points. Its image
\(B\) is an abelian subvariety and \(G/B\) is affine: it is
\(U/(U\cap B)\), the quotient of a vector group by a finite
subgroup scheme. Thus all pointed proper-curve parameters in
\(G\) land in \(B\).

For equality one must realize every \(b(t)\) on the fixed
\(X\). Choose a smooth projective curve \(P\subset J^{(p)}\)
through \(0,t\), by successive sufficiently positive hyperplane
sections through the two points (use the variety itself in
dimension one). Pull the normalized Poincar\'e bundle on
\(V\times J\) back to \(V\times P\) by \(v\).
Its obstruction over \(E\times P\) has only a mixed component,
since \(H^2(V,L)=H^2(P,\OO_P)=0\); it vanishes by
\(v^*\alpha_{z_i}=0\). Adjust its lift at \(0\) by a constant
bundle. The resulting morphism \(P\to G\) equals \(b|_P\),
since their difference maps to \(U\) and is zero at \(0\).
For \(n\ge2\), K\"unneth gives
\(H^2(V\times P,L^n\boxtimes\OO_P)=0\). The family lifts
through all orders, hence to an actual bundle on \(Z\times P\)
with this second jet by the approximation argument above.
Consequently \(b\) identifies \(J^{(p)}(k)\) with the entire
ordinary source. On the target, projection to \(J(k)\) is
\(v\). The connected part of \(D\) contributes no additional
geometric points. Since relative Frobenius is bijective there,
the kernel has the claimed \(p\)-rank. Ordinary smooth plane
curves of arbitrarily large genus exist in every characteristic
by Miller's generic ordinarity theorem \cite[p.~96]{Miller}.
This completes the proof of Theorem~\ref{examples}.

\section{From the local Picard functor to actual curve families}
Let \(G=\mathbf{Pic}^{\mathrm{loc}}_{R/k}\) be the local Picard functor
on henselized parameter products in the sense of Boutot and
Koll\'ar. The ordinary definition throughout the paper uses
the original product with the parameter.

\begin{lemma}\label{etale}
Let \(R\) be an excellent strictly henselian normal local domain
of dimension \(N\ge3\), possibly of mixed characteristic. No
coefficient field is required. Finite \'{e}tale restriction from
\(X\) to \(Y\) is fully faithful. It is an equivalence if
\(N\ge4\) and \(X\) is regular. If \(Y\) is regular the same
respective assertions give an injection and an isomorphism on
\(\Pic[n]\) for every \(n\) invertible in \(R\).
\end{lemma}
\begin{proof}
Put \(A=\widehat R\). It is normal, complete local, and
\(f\)-adically complete, since its powers \((f^j)\) are
\(\mathfrak m_A\)-adically closed. It has a dualizing complex
and \(A_f\) satisfies \(S_2\). The complete-ring restriction
functor is fully faithful \cite[Tag 0EK5]{Stacks}. If \(X\)
is regular, the regular completion map gives regularity off
the closed fibre. A closed point of \(\Spec A_f\) is closed
in the Jacobson puncture \cite[Tag 02IM]{Stacks}; its quotient
in \(A\) has dimension one. In dimension \(N\ge4\) its local
ring has dimension \(N-1\ge3\) and is categorically pure.
Thus the complete-ring restriction is essentially surjective
\cite[Tags 0BMA(1), 0EK9]{Stacks}. Apply Elkik's finite-cover
equivalence on the punctures of the henselian rings \(R\) and
\(R/f\) and their completions \cite[III, Th.~5 and corollary,
pp.~577--579]{Elkik}. These equivalences commute with restriction.
For \(Y\) regular, Hartogs identifies the units on \(X\) with
\(R^\times\) and those on \(Y\) with the units of the product
of the finite normal local branches of \((R/f)_{\mathrm{red}}\).
Each has dimension at least two and separably closed residue
field (the residue extension is finite purely inseparable).
Hensel's lemma gives \(n\)-divisibility of both unit groups.
Apply the finite-cover comparison to \(\mu_n\)-torsors and
their actions, then the Kummer sequence.
\end{proof}

\begin{theorem}\label{thm-local-ordinary-injection}
For $N\ge3$, the restriction $J^1(X)\to J^1(Y)$ is injective in characteristic zero and its kernel is $p$-primary torsion in characteristic $p>0$.
When $N=2$ the target is zero while the source need not be, so injectivity fails; at $N=3$ surjectivity can fail even when $R$ is regular. Both failures occur integrally for every $k$ and rationally whenever $k$ is not algebraic over a finite field.
\end{theorem}

Bhatt and de Jong prove the corresponding kernel assertion for the entire local Picard group in dimension at least four in positive characteristic, and in characteristic zero under the additional condition $\operatorname{depth}(R/f)\ge2$ \cite[Theorem 0.1]{BdJ}. The assertion above for ordinary classes also covers dimension three and permits depth one for the quotient. Koll\'ar describes the local Picard functor and its relation to henselized families \cite[Definitions 3.1--3.4]{Kollar}.

A prime-to-characteristic torsion line gives a connected Kummer
cover. Connectedness of its punctured section excludes its
trivialization there. A normalized Poincar\'e bundle then places
an ordinary difference in an abelian subvariety; the Kummer
test forces the closed kernel on this abelian variety to be finite.
\begin{proof}
By Lemma~\ref{etale}, prime-to-characteristic torsion in the full Picard group restricts injectively.

We next place one ordinary relation in an abelian variety. For a line bundle on $X\times T$ choose $t_0\in T(k)$, divide by its fibre at $t_0$ pulled back to the product, and twist by a bundle on $T$ to give degree zero on every $T$-fibre. The representing property of the rigidified Jacobian gives a map $X\to\Pic^0(T)$, and the normalized family is the pullback of the Poincar\'e bundle. Duality gives a family on $X\times\Pic^0(T)^\vee$, homomorphic in its parameter, containing the original endpoint difference. A sum of differences is obtained by taking products of abelian parameters. 

Let $G$ be Boutot's local Picard functor of $R$ formed with henselized parameter products. Boutot's representability theorem gives a separated locally finite-type group scheme since the completion is normal of dimension at least three \cite[Introduction, Th.~1(ii), p.~VII and its following paragraph]{Boutot}. Its $k$-points are $\Pic(X)$ because $R$ is henselian and $k$ algebraically closed. The preceding family defines a homomorphism from an abelian variety into $G$, whose image $B$ is a closed abelian subvariety. Map $B$ to the product of the local Picard functors of the normal local factors of $R/(f)$; on $k$-points this is restriction. The maps on henselized parameter products exist because extension of the maximal ideal has the same radical as the maximal ideal of each factor. Their unit sections are representable closed immersions by \cite[Introduction, Theorem 1(i)]{Boutot}, since the factors have depth at least two. Hence their common kernel in $B$ is a closed subgroup scheme. Its geometric points contain no nontrivial prime-to-characteristic torsion by Lemma~\ref{etale}. Its reduced identity component therefore has dimension zero: a positive-dimensional abelian subvariety has nonzero $\ell$-torsion for each prime $\ell$ invertible in $k$. The kernel in $B$ is finite, and its points have precisely the asserted torsion restriction. The argument applies to each ordinary class.

For the boundary take a smooth plane cubic $E/k$ with a $k$-point and let $R_2$ be the completed vertex local ring of its cone. The puncture $X_2$ has an injection $\Pic^0(E)(k)\hookrightarrow J^1(X_2)$: pull a bundle back along the projection of the resolved cone to $E$ and restrict to the puncture. The exceptional divisor has degree $-3$ on $E$, so no nontrivial degree-zero bundle is killed. The diagonal on $E\times E$ realizes the differences of points. A transverse plane line cuts three distinct points on $E$, and the corresponding principal slice of the cone has regular zero-dimensional puncture and trivial Picard group. For $N=3$ take the regular local ring $k[[x,y,z]]$ and the cubic as divisor. Its puncture has trivial Picard group by factoriality and the target is $X_2$. Nonzero prime-to-characteristic torsion points exist on every elliptic curve. In positive characteristic with transcendental $k$, choose $E$ over $\overline{\mathbb F}_p$: the function field of $E$ embeds in $k$, and its generic point is not torsion since the torsion of the constant curve is defined over $\overline{\mathbb F}_p$. In characteristic zero use $E:y^2=x^3-2$ with $(3,5)$. This point already has infinite order over \(\Q\). Enumeration gives six points modulo five and seven points modulo seven, including the point at infinity. At either good prime the kernel of reduction has no prime-to-residue-characteristic torsion: multiplication by an invertible integer has invertible linear coefficient on the formal parameter. The two counts thus rule out all rational torsion. This proves rational failure in the indicated fields.
\end{proof}

\begin{lemma}\label{lem-local-fixed-realization}
If $N\ge3$, every $k$-point of a closed abelian subvariety of $G=\mathbf{Pic}^{\mathrm{loc}}_{R/k}$ belongs to $J^1(X)$.
\end{lemma}
Choose a proper regular alteration, extend the punctured line
bundle on parameter charts, and glue its formal extension.
Approximation preserves the closed-fibre family. Properness of
the parameter makes its endpoint differences independent of the
choice of approximation. The norm returns a multiple to the
original puncture, and the abelian point is divisible.
\begin{proof}
We first construct a proper regular integral alteration $a:Z\to\Spec R$. The excellent completion $\widehat R$ is normal with regular puncture, since its closed fibre over $R$ is $k$ and completion is regular. Its power-series presentation over $k$ has an isolated formal singularity, by the formal Jacobian criterion over a perfect field \cite[Prop.~2.5]{HW}. Artin's algebraization theorem \cite[Thm.~3.8]{Artin} gives an essentially finite-type local model $R_0$ with the same completion. Approximate the formal coordinates of a presentation of $R_0$ modulo $\mathfrak m^2$ in $R$, using henselian G-ring approximation \cite[Tag 07QY]{Stacks}. The map $R_0\to R$ thus obtained induces a surjection on completions by successive approximation. It is injective there since the complete domains have equal dimension. The map $R_0\to R$ is regular by faithfully flat descent from the completion of $R_0$ \cite[Tag 07NT]{Stacks}. Apply de Jong's alteration theorem to a normal integral neighborhood of the algebraic point \cite[Thm.~4.1]{deJong}. Base change to $R$ preserves regularity. A connected component meeting the generic fibre gives $Z$. Let $e$ be its generic degree. The finite Stein algebra $S=\Gamma(Z,\mathcal O_Z)$ is a normal domain, local by henselianity, with residue $k$ and maximal ideal $\mathfrak n$.

Fix a smooth connected projective curve $P$ and a map $u:P\to G$. On sufficiently small affine \'etale charts $V=\Spec D\to P$, represent $u$ by line bundles on punctured henselized pairs over $R\otimes_kD$. Pull back to the corresponding base changes of $Z$. These schemes are regular (smooth parameter and regular henselization), so divisorial closure extends the bundles over the exceptional fibre. Complete the extensions along that fibre. For a fixed punctured class the ambiguity in the local extension classes is a constant sheaf $\mathbb Z^s$, indexed by the prime divisors $E_i$ on $Z$ over the closed point. On connected charts these prime divisors are $E_i\times V$, as one sees on the closed fibre, preserved by henselization and completion. They have no principal relations: a rational function with this support and its inverse are units away from the fibre. On the normal Stein base Hartogs extends both, since the omitted locus has codimension $N$. This argument persists under flat chart base change and completion: the chart is smooth, the completed base is normal by excellence, and the fibre retains its codimension. The local extension classes agree after modifying by vertical divisors, since $H^1_{\mathrm{et}}(P,\mathbb Z^s)=0$. Indeed the constant sheaf is the direct image from the generic point on the normal curve, so degree-one cohomology injects into continuous homomorphisms from its absolute Galois group to the discrete free lattice.

Choose a $k$-point of the closed fibre and rigidify there, allowing pullback twists from charts. The automorphisms preserving the rigidification form the sheaf $\mathcal U(V)=1+\mathfrak n\widehat{S\otimes_kD}$. Flat base change and formal functions give this formula for global formal units. Its successive $\mathfrak n$-adic quotients are $(\mathfrak n^j/\mathfrak n^{j+1})\otimes_k\mathcal O_P$. On affine \'etale parameter charts every finite affine \'etale cover has an exact additive Amitsur complex in positive degrees for each quotient. A multiplicative cocycle is killed to successive orders by lifting additive cochains and dividing by their coboundaries. The cochains converge on each affine intersection in the completed rings. Positive \v Cech cohomology on this basis vanishes, so the basis criterion gives the same for sheaf cohomology \cite[Tag 03F9]{Stacks}. A cover of $P$ by two affine opens gives $H^2_{\mathrm{et}}(P,\mathcal U)=0$. The gerbe of rigidified representatives is neutral \cite[Tag 0CK0]{Stacks}; the affine charts and overlaps have vanishing $H^1$. Effective descent at every order gives a formal bundle. Grothendieck existence yields a line bundle on $Z_{\widehat R}\times P$, proper over $\widehat R$.

There is an actual bundle on $Z\times P$ with the same closed-fibre restriction. Indeed $\widehat R$ is a filtered colimit of smooth $R$-algebras by Popescu's theorem. Finite presentations for the bundle, its inverse and the special-fibre isomorphism descend to one stage (for the isomorphism one uses the reductions of the system modulo $\mathfrak m$). Its specified residue point lifts to $R$ by smooth henselian lifting. Endpoint differences on the completion are preserved: the quotient of the two bundles is trivial on $Z_0\times P$. On each thickening $Z_n$ its map from $P$ lands in the kernel of $\Pic_{Z_n/k}\to\Pic_{Z_0/k}$. Raynaud's theorem makes this kernel quasi-affine; see \cite[Prop.~1.4]{Base}, so this map is constant. For the difference of two endpoints the trivializations at different orders form a Mittag--Leffler system: the images in a fixed level of global function algebras stabilize by finite dimensionality, and units in each image lift to units, component by component in these Artin algebras. Formal full faithfulness gives a trivialization on the completion.

The alteration is finite flat over an open of $X$ containing its codimension-one points. Over such a point the normal finite Stein cover is regular of dimension one locally, and a proper birational modification of a normal integral curve is an isomorphism. Take the norm of the bundle on this finite flat open times $P$. It extends over $X\times P$ by regularity and codimension two. Its endpoint differences on the completion are $e(u(t)-u(t_0))$, by the local formal extensions on the puncture and the norm formula. Faithfully flat completion detects equality by descent of freeness of a reflexive rank-one module over a local ring. For $b\in B(k)$ in a closed abelian subvariety choose $b'$ with $eb'=b$, then a smooth projective curve in $B$ through $0,b'$ (successive Bertini sections with prescribed base points). The norm family realizes $b$ on the fixed puncture.
\end{proof}

\begin{theorem}\label{thm-local-positive-surj}
For $N\ge4$ in characteristic $p>0$, restriction $J^1(X)\to J^1(Y)$ is surjective. Its rationalization is an isomorphism.
\end{theorem}
Finite \'{e}tale restriction identifies the prime-to-\(p\) torsion.
Its density lifts a target abelian variety up to an extension
whose kernel has bounded \(p\)-power exponent. Multiplication
by that exponent factors through the quotient and gives a proper
abelian lift.
\begin{proof}
Lemma~\ref{etale} identifies all prime-to-\(p\) Picard torsion on the two punctures.

Let $H$ be the product of the local Picard schemes of the normal local factors of $R/(f)$; these have dimension at least three. The restriction homomorphism is $r:G\to H$. The component group of $G$ is finitely generated. For the essentially finite-type model this is the local N\'eron--Severi theorem for normal singularities \cite[Def.~3.4 and the following paragraph]{Kollar}. The pointed regular map in Lemma~\ref{lem-local-fixed-realization} induces isomorphisms of completions on all henselized finite-type parameter products, so their punctured Picard groups agree naturally by \cite[III, cor., p.~573]{Elkik}. Sheafification identifies their locally finite-type group schemes.

An ordinary target point belongs to a closed abelian subvariety $B\subset H$, by the Jacobian construction in Theorem~\ref{thm-local-ordinary-injection}. Choose $\ell\ne p$ avoiding the torsion of the component group. The unique lifts of $B[\ell^j](k)$ belong to $G_0=(G^0)_{\mathrm{red}}$. Their images are dense in $B$. It follows that $E=(G_0\cap r^{-1}B)^0_{\mathrm{red}}$ maps onto $B$: its finitely many translates have closed images and together cover $B$. Its kernel $K$ has no prime-to-$p$ torsion points by Lemma~\ref{etale} on the full Picard group. By Chevalley's theorem its reduced identity component is unipotent. A torus contributes prime-to-$p$ torsion, and torsion in an abelian quotient lifts since multiplication by $\ell$ on a connected commutative affine group is surjective on $k$-points. The same argument rules out prime-to-$p$ torsion in the finite component group. Hence $K_{\mathrm{red}}$ is killed by a power $p^a$ and is affine. A nilpotent thickening of an affine is affine. Embed $K$ in some $\mathrm{GL}_d$. Its universal matrix raised to $p^a$ is $I+M$ with entries in the nilradical. Raising to another sufficiently high $p$-power gives the identity. Thus $[p^s]_E$ factors through the faithfully flat quotient $E\to B$. The resulting morphism $B\to E$ has a closed abelian image mapping onto $B$, since the composite is $[p^s]_B$. This gives a lift on $k$-points; Lemma~\ref{lem-local-fixed-realization} realizes it by an ordinary family. The rational assertion follows from the kernel theorem.
\end{proof}

\begin{proposition}\label{prop-local-ordinary-source-cone}
Let \(V/k\) be smooth connected projective over an algebraically closed field, of dimension at least three, and \(L\) very ample with full section ring generated in degree one. Let \(X\) be the strict-local cone puncture, \(\rho:X\to V\) the radial projection, and \(Y=V(f)\cap X\) regular for any nonzero element \(f\) of the maximal ideal. Then \(\rho^*\) identifies \(\operatorname{Pic}^0(V)(k)\) with \(J^1(X)\), and ordinary restriction onto \(J^1(Y)\) is surjective. Its kernel is finite, zero in characteristic zero and \(p\)-primary in characteristic \(p\).

\end{proposition}
The Poincar\'e family on the cone base gives every radial
degree-zero line bundle. One invertible prime detects all other
possible abelian parameters by density of its power torsion.
\begin{proof}
Let \(i:V\to Z\) be the zero section in the strict-local resolved cone and \(\pi:Z\to V\) its retraction. The normalized Poincar\'e bundle on \(V\times A\), for \(A=(\operatorname{Pic}^0_{V/k})_{\mathrm{red}}\), supplies an actual family. Its point map to \(\operatorname{Pic}(X)\) is injective: if \(\pi^*Q\) is trivial off \(V\), it is \(\mathcal O_Z(bV)\); then \(Q=L^{-b}\) has degree zero only when \(b=0\). The image \(P\) of \(A\) in the local Picard scheme is proper and closed.

Choose a prime \(\ell\) invertible in \(k\) avoiding the finite torsion of \(\operatorname{NS}(V)/\mathbb Z[L]\). Every \(\ell^n\)-torsion line bundle \(M\) on \(X\) extends by divisor closure to \(\widetilde M\) on regular \(Z\), with \(\widetilde M^{\ell^n}=\mathcal O_Z(bV)\). Its restriction \(Q\) to \(V\) satisfies \(Q^{\ell^n}=L^{-b}\). Adjusting \(\widetilde M\) by an integral multiple of \(V\) makes \(Q\) algebraically trivial by the prime choice, and then \(b=0\) by degree. The resulting discrepancy \(\widetilde M\otimes\pi^*Q^{-1}\) is \(\ell^n\)-torsion and trivial on \(V\). Its Kummer torsor on \(V\) is trivial since the global units there are \(k^\times\). The equivalence on finite \'etale covers between a proper scheme over a henselian local ring and its closed fibre therefore trivializes it on \(Z\) \cite[Tag 0A48]{Stacks}. All \(\ell\)-power torsion on \(X\) lies in \(P\).

In dimension \(N\ge4\) Lemma~\ref{etale} applies to this \(\ell\) in every characteristic. Thus each \(\ell\)-power torsion point on \(Y\) is the restriction of one on \(X\). Each ordinary point on either puncture belongs to a closed abelian subvariety of the associated local Picard scheme, by the Jacobian argument in Theorem~\ref{thm-local-ordinary-injection}. The union of the \(\ell\)-power torsion is dense in each such subvariety. The closed images of \(P\) consequently contain all ordinary points, both on \(X\) and on \(Y\). Every point of \(P\) comes from the actual Poincar\'e family, proving both point assertions. The kernel in \(A\) is a finite group scheme: otherwise it contains a positive-dimensional abelian subvariety with nonzero prime-to-characteristic torsion, contrary to the Kummer injection for every such prime. This gives the asserted kernel on points.
\end{proof}
On such a cone the second neighbourhood of the vertex divisor splits
along the radial projection. In Theorem~\ref{examples} it does not:
its first-jet class is \(\ell\xi\), and in characteristic zero the
Picard extension it induces contains no nonzero abelian subvariety.
This is why the ordinary source vanishes there.

\section{The largest abelian subvariety and simultaneous families}
\begin{proof}[Proof of Theorem~\ref{general}]
Laurent and Schr\"oer give the largest abelian subvariety of an
algebraic group and its functoriality
\cite[\S7, before Th.~7.2 and Th.~7.2]{LaurentSchroer}.
Apply this to the reduced identity component; the following
dimension argument suffices over our algebraically closed field.
Let \(A\) be a closed abelian subvariety of \(G_X\) of maximum
dimension. Such a maximum exists because the identity component
of the locally finite-type group scheme has finite dimension.
The sum of two abelian subvarieties is the reduced image of the
proper addition map on their product, hence is another abelian
subvariety. Maximal dimension now gives a unique largest \(A\).
The Jacobian construction in the proof of
Theorem~\ref{thm-local-ordinary-injection} puts every ordinary
point in \(A\). Lemma~\ref{lem-local-fixed-realization} gives
the reverse inclusion.

The corresponding miniversal-cycle assertion for smooth
projective varieties is due to Murre
\cite[Lem.~1.6.2 and Cor.~1.6.3]{Murre}, and for regular
homomorphisms in a wider setting to Achter, Casalaina-Martin
and Vial \cite[Lem.~4.7]{ACMV}. The local Picard functor uses
a henselized product; the point-realization lemma above supplies
the bundles on the fixed product required here.
Consider all the actual line bundles on \(X\) times abelian
varieties obtained by transposing normalized Jacobian families
as in that same proof. Their images are abelian subvarieties
of \(A\); the sum of finitely many of largest possible dimension
contains all of them. Its points contain all of \(A(k)\) by the
point-realization lemma, so it equals \(A\), even over a countable
field. The exterior tensor product over the common \(X\) is one
actual line bundle on \(X\times D\) for the corresponding finite
product \(D\) of abelian parameters. It is trivial over \(0\)
and induces a surjection \(d:D\to A\). Choose a complementary
abelian subvariety to \((\ker d)^0_{\mathrm{red}}\); its map to
\(A\) is an isogeny. Some positive integer \(n\) kills its finite
kernel scheme, so \([n]\) descends to an isogeny in the reverse
direction. Pulling the actual line bundle back by this map to \(D\)
realizes \([n]\) on \(X\times A\). This changes the parameter
only once, independently of the point to be realized.

At \(N=3\) the target local branches have dimension two; only
closedness of the unit sections of their local Picard functors
was needed to show that the kernel in any abelian source
is finite. Apply that argument to \(A=A_X\) itself.
At \(N\ge4\) the target Picard schemes are represented. The
restriction of \(A_X\) is an abelian subvariety of their product,
contained in \(A_Y\). The injection in characteristic zero has
trivial scheme kernel because finite group schemes are reduced in
characteristic zero. In positive characteristic
Theorem~\ref{thm-local-positive-surj} gives surjectivity on
geometric points, hence surjectivity of the proper map.
Its finite kernel scheme has \(p\)-power order: its reduced
\'etale quotient has only \(p\)-power torsion, and a finite
connected group scheme over a perfect field of characteristic
\(p\) has \(p\)-power order. Equivalently, the finite kernel
in an abelian variety has primary decomposition and every
prime-to-\(p\) factor is \'{e}tale. Thus the restriction is
the asserted isogeny. Composition is the original pullback of
line bundles, which preserves ordinary fixed-product families
at every step.
\end{proof}
\begin{corollary}\label{table}
For each fixed algebraically closed coefficient field the exact
universal dimension ranges for \(J^1(X)\to J^1(Y)\) are as follows.
Both properties hold exactly on the intersection of their columns.
\[
\begin{array}{lll}
\toprule
\text{field and coefficients}&\text{injective}&\text{surjective}\\
\midrule
\operatorname{char} k=0,\ \Z\text{ or }\Q
        &N=1\ \text{or}\ N\ge3& N\le2\\
\operatorname{char} k=p,\ \Z
        &N=1&N\le2\ \text{or}\ N\ge4\\
k=\overline{\mathbb F}_p,\ \Q
        &\text{all }N&\text{all }N\\
k\supsetneq\overline{\mathbb F}_p,\ \Q
        &N=1\ \text{or}\ N\ge3&N\le2\ \text{or}\ N\ge4\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
In dimension one both groups vanish; in dimension two the target
vanishes. The elliptic cones in
Theorem~\ref{thm-local-ordinary-injection} give the required
failures in dimensions two and three, including rational failure
in characteristic zero and over every transcendental extension
of \(\overline{\mathbb F}_p\). In higher dimensions use
Theorems~\ref{examples} and~\ref{general}; in characteristic zero
the cokernel in Theorem~\ref{examples} has rational dimension \(|k|\).
Over \(\overline{\mathbb F}_p\) each difference of marked
parameter points is torsion in the parameter Jacobian, by
descent to a finite field. Acting on the family by this
degree-zero zero-cycle shows that its fibre difference is torsion.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved ordinary divisor
injectivity in characteristic zero, the \(p\)-primary bound and
positive-characteristic surjectivity, and the realization of
individual points by proper-curve families in \emph{Grothendieck's
local Lefschetz conjectures for algebraic cycles}, 30 November 2026.
It also constructed a deformed plane quartic with zero ordinary
source in characteristic zero, the quartic Verschiebung classes
in positive characteristic, and the rank-three additive full
Picard kernel for a split cone, where the ordinary Jacobian map
is an isomorphism at the same time. It proved ordinary surjectivity for arbitrary regular cuts of a smooth cone and the mixed-characteristic finite-cover comparison. Claude Opus 5.5 (Anthropic)
at effort max reviewed the November manuscript on 1 December.
In \emph{Residue fields, ordinary restriction and exceptional
fibres in the local Lefschetz problem}, 3 December 2026,
GPT-6 Astra (OpenAI), ChatGPT Pro mode, compressed the smooth-cone and fixed-family arguments and separated the two coefficient-field
cases in the divisor dimension table. Its genus-three example
already gave a Jacobian subgroup of the ordinary cokernel over
every algebraically closed characteristic-zero field in local
dimensions at least four. By Frey--Jarden this already implies
rational failure of surjectivity over each such field.
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max,
constructed the pairs with a prescribed Jacobian, computed both
complete maps on the same deformed pair for each prescribed curve,
including \(q<g\), and gave the simultaneous abelian family
up to isogeny. GPT-6.2 Astra (OpenAI), in Codex, at reasoning
effort ultra, computed the additional free cyclic summand of the
full restriction kernel at the three-dimensional endpoint and
identified the depth-two locus. GPT-6.2 Astra (OpenAI), in Codex,
at reasoning effort max, calculated the two layers of the local
cohomology module and identified the action of the section equation
with the additive subgroup of the Picard kernel.
The embedded curve deformation, first-jet
calculation and finite-jet descent are also used in
\emph{Verschiebung kernels of unbounded rank in ordinary Chow
restriction on punctured local schemes}. Radial specialization
also occurs in \emph{Kodaira--Spencer cokernels
compute nonradial curve classes on strictly local cones in
characteristic zero}; the principal-unit filtration on split cones
is also used in \emph{Frobenius lifts exceptional Chow classes and
plane cones have unbounded divisor torsion}.
Gemini 4 Neon (Google) at extra high effort verified the local cohomology and boundary calculations, opened accessible primary sources, and staged the manuscript on 11 December 2026. No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.
\begingroup\raggedright

\endgroup
\end{document}